\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue]{hyperref}
\hypersetup{
  pdftitle={A Quantitative Stability Bound for the Regular Cyclic Maximizer of Pluecker Participation},
  pdfauthor={Adam Guetz},
  pdfkeywords={positive Grassmannian, Pluecker participation, regular cyclic point, quantitative stability, compound matrices}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Part}{Part}
\DeclareMathOperator{\ov}{ov}
\DeclareMathOperator{\Pf}{Pf}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\Partpm}{\Part_{\pm}}

\title{A Quantitative Stability Bound for the Regular Cyclic\\
Maximizer of Pl\"ucker Participation}
\author{Adam Guetz\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}}
\date{December 15, 2026}

\begin{document}
\maketitle

\begin{abstract}
The Pl\"ucker participation ratio
\(\Part(C)=\bigl(\sum_I\Delta_I\bigr)^2/\sum_I\Delta_I^2\) on the positive Grassmannian
\(\Gr_{>0}(k,n)\) is maximized at the regular cyclic point \(E\), with the value
\(\prod_{r\le m}\cot^2\bigl((2r-1)\pi/2n\bigr)\) for \(k=2m\) and
\(n\prod_{r\le m}\cot^2(r\pi/n)\) for \(k=2m+1\); the maximizer is unique.  This note offers a
\emph{quantitative} form of that uniqueness as a proof candidate.  Write
\(\ov(C,E)=\langle\widehat\xi_C,\widehat\xi_E\rangle^2\) for the squared Pl\"ucker overlap, i.e.\ the
product of the squared cosines of the principal angles between the two planes.  The candidate statement
is that for all \(n\ge3\), \(1\le k\le n-1\) and \emph{every} real \(k\)-plane \(C\in\Gr(k,n)\),
\[
  1-\ov(C,E)\;\le\;K_{k,n}\Bigl(1-\frac{\Partpm(C)}{\Part(E)}\Bigr),
  \qquad
  K_{k,n}=\tfrac12\Bigl(1+\frac{\sin(k\pi/n)}{\sin(\pi/n)}\Bigr)=\frac{1}{1-\rho_{k,n}},
\]
where \(\Partpm\) is the signed participation functional of an oriented plane (equal to \(\Part\) on
\(\Gr_{>0}\)) and \(\rho_{k,n}=\cot\bigl((k+1)\pi/2n\bigr)/\cot\bigl((k-1)\pi/2n\bigr)\).  A plane whose
participation is within a factor \(1-\varepsilon\) of the maximum is therefore within
\(\sqrt{K_{k,n}\varepsilon}\) of \(E\) in operator norm of projectors.  The mechanism is a spectral gap:
for even \(k=2m\), \(\Partpm\) is the quadratic form of the symmetric compound \(\wedge^{2m}A\) of the
sign kernel \(A\) evaluated on the unit Pl\"ucker vector; its top eigenvalue is \(\Part(E)\), is simple,
and the next eigenvalue is exactly \(\rho_{k,n}\) times it --- \(\rho\), not \(\rho^2\).  The odd case
contracts by \(\eta=\sum_ie_i\) and carries an extra factor \(a=\norm{P_C\widehat\eta}^2\), absorbed
because \(K_{k,n}\ge1\).  The constant is best possible for every \(1\le k\le n-1\), on \(\Gr(k,n)\) and
--- by openness of the top cell --- on \(\Gr_{>0}(k,n)\); for \(2\le k\le n-2\) it is approached and not
attained, because equality in the bound forces \(C=E\): the span of \(\xi_E\) and the second eigenspace of
the compound meets the cone of decomposable vectors only along \(\R\xi_E\).
Everything here is a \textbf{proof candidate pending external review}, and no novelty is claimed.
Exact computer checks for \(3\le n\le10\) corroborate the statements and enter no proof.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection*{What this note does}

The companion paper \cite{PPCP} gives a proof candidate that the Pl\"ucker
participation ratio on \(\Gr_{>0}(k,n)\) is maximized exactly at the regular cyclic point, with an
explicit cotangent-product value, and that the maximizer is unique.  Uniqueness is a qualitative
statement: it says nothing about a plane whose participation is merely \emph{close} to maximal.  This
note supplies a candidate quantitative companion, with a constant that is explicit, elementary, and best
possible.

Two points frame what follows.

\emph{Status.}  Every statement below is offered as a \textbf{proof candidate pending external review}.
The arguments are written out in full; exact computations for \(3\le n\le10\)
(Appendix~\ref{sec:evidence}) corroborate them and enter no proof.  Nothing here is claimed as
established, and no claim of novelty is made: quantitative stability of comass maximizers and
Wirtinger-type rigidity are adjacent literatures, and the search reported in \S\ref{sec:priorart} did
not cover MathSciNet or zbMATH.

\emph{Domain.}  The bound is argued for the signed functional \(\Partpm\) on \emph{all} real
\(k\)-planes, not only on the positive Grassmannian; no positivity is used in the argument.  Positivity
enters at exactly two places: identifying the top eigenline with the cyclic point of \cite{PPCP}, and
keeping the sharpness curve inside \(\Gr_{>0}(k,n)\) (Proposition~\ref{prop:openness}).  Sharpness on a
larger domain does not imply sharpness on a smaller one, and the transfer needs the openness of the top
cell; that hypothesis is stated and used explicitly.

\subsection*{The statement}

Throughout, \(n\ge3\), \(1\le k\le n-1\), and \(m=\lfloor k/2\rfloor\).  Set
\begin{equation}\label{eq:constants}
  \rho_{k,n}=\frac{\cot\bigl((k+1)\pi/2n\bigr)}{\cot\bigl((k-1)\pi/2n\bigr)}\quad(2\le k\le n-1),
  \qquad \rho_{1,n}:=0,
  \qquad
  K_{k,n}=\frac12\Bigl(1+\frac{\sin(k\pi/n)}{\sin(\pi/n)}\Bigr).
\end{equation}
At \(k=n-1\) the numerator is \(\cot(\pi/2)=0\), so \(\rho_{n-1,n}=0\).  Lemma~\ref{lem:constant} shows
\(K_{k,n}=1/(1-\rho_{k,n})\) and \(K_{k,n}\ge1\), with equality exactly at \(k\in\{1,n-1\}\).

\begin{theorem}[quantitative stability; candidate]\label{thm:main}
Let \(n\ge3\) and \(1\le k\le n-1\), let \(E\subset\R^n\) be the cyclic Fourier \(k\)-plane
\eqref{eq:Edef}, and let \(C\in\Gr(k,n)\) be any real \(k\)-plane.  Then
\[
  1-\ov(C,E)\;\le\;K_{k,n}\Bigl(1-\frac{\Partpm(C)}{\Part(E)}\Bigr).
\]
In particular, for \(C\in\Gr_{>0}(k,n)\), where \(\Partpm=\Part\), the same bound holds for the
participation ratio of \cite{PPCP}.
\end{theorem}

\begin{theorem}[the constant is best possible; candidate]\label{thm:sharp}
For every \(n\ge3\) and \(1\le k\le n-1\), no constant smaller than \(K_{k,n}\) satisfies the inequality
of Theorem~\ref{thm:main}, already on \(\Gr_{>0}(k,n)\).  More precisely:
\begin{enumerate}
\item for \(k\in\{1,n-1\}\) one has \(\rho=0\), \(K_{k,n}=1\), and the inequality is an \emph{identity}
      \(1-\ov(C,E)=1-\Partpm(C)/\Part(E)\) for every \(k\)-plane \(C\);
\item for \(2\le k\le n-2\) there is an explicit real-analytic curve \(t\mapsto C(t)\) with
      \(C(0)=E\), lying in \(\Gr_{>0}(k,n)\) for all small \(t>0\), along which the ratio
      \(\bigl(1-\ov\bigr)/\bigl(1-\Partpm/\Part(E)\bigr)\) is strictly increasing as \(t\downarrow0\)
      with limit \(K_{k,n}\); the supremum \(K_{k,n}\) is \emph{not} attained, because equality in
      Theorem~\ref{thm:main} forces \(C=E\) (Lemma~\ref{lem:equality},
      Corollary~\ref{cor:equality}).
\end{enumerate}
\end{theorem}

\begin{corollary}[projector form; candidate]\label{cor:projector}
If \(\Partpm(C)\ge(1-\varepsilon)\Part(E)\) then
\(\norm{\Pi_C-\Pi_E}_{\mathrm{op}}\le\min\bigl\{1,\sqrt{K_{k,n}\,\varepsilon}\bigr\}\), where
\(\Pi_C,\Pi_E\) are the orthogonal projectors.  The coefficient is not claimed optimal.
\end{corollary}

The mechanism is short enough to state here.  For even \(k=2m\), the participation of a plane is the
quadratic form of the \(2m\)-th compound (exterior power) of the sign-kernel matrix \(A\), evaluated on
the unit Pl\"ucker vector:
\(\Partpm(C)=\langle\widehat\xi_C,\wedge^{2m}A\,\widehat\xi_C\rangle\).  That compound is symmetric; its
eigenvalues are the products of \(2m\) eigenvalues of \(A\); the largest is
\(\prod_{r\le m}\sigma_r^2=\Part(E)\), it is \emph{simple}, its eigenline is the Pl\"ucker line of \(E\),
and the second largest is exactly \(\rho\) times it.  A Rayleigh decomposition then gives
Theorem~\ref{thm:main} with \(K=1/(1-\rho)\).  The one subtlety in the gap computation is that the
competitor is \emph{not} the plane obtained by exchanging the whole \(m\)-th singular pair for the
\((m+1)\)-st (which would give \(\rho^2\)) but the two \emph{mixed} exchanges, which give \(\rho\)
(Lemma~\ref{lem:gap}); the constant is governed by \(\rho\), not \(\rho^2\).  The odd case
(Theorem~\ref{thm:main} for \(k=2m+1\)) contracts by \(\eta=\sum_ie_i\) and runs the even argument
inside \(\eta^\perp\), but only after supplying a factor \(a=\norm{P_C\widehat\eta}^2\) that a naive
``contract and repeat'' misses; it is absorbed by \(K_{k,n}\ge1\) (\S\ref{sec:odd}).

\subsection*{Relation to the companion papers}

The flagship \cite{PPCP} supplies the reductions used here, as inputs (P1)--(P6) of
\S\ref{sec:setup}.  The boundary companion \cite{RCPB}, which treats collision cells on the boundary of
the positive Grassmannian, is not used.  As a by-product, the same spectral gap gives a second proof of
the flagship's uniqueness corollary that avoids its equality-case arguments (Remark~\ref{rem:pp3}).

\section{Setup and imported facts}\label{sec:setup}

Fix the orthonormal basis \(e_0,\dots,e_{n-1}\) of \(\R^n\); all index sets are subsets of
\(\{0,\dots,n-1\}\).  For \(I=\{i_1<\dots<i_k\}\) write \(e_I=e_{i_1}\wedge\dots\wedge e_{i_k}\), an
orthonormal basis of \(\wedge^k\R^n\).  An oriented \(k\)-plane \(C\) with basis matrix \(M\)
(\(n\times k\), columns a basis) has Pl\"ucker representative \(\xi_C=\sum_I\det(M_I)e_I\), where
\(M_I\) is the \(k\times k\) submatrix on rows \(I\); by Cauchy--Binet
\(\norm{\xi_C}^2=\sum_I\det(M_I)^2=\det(M^{\mathsf T}M)\).  Write \(\widehat\xi_C=\xi_C/\norm{\xi_C}\).
For two \(k\)-planes put
\[
  \ov(C,E)=\langle\widehat\xi_C,\widehat\xi_E\rangle^2
  =\det\bigl(Q_C^{\mathsf T}Q_E\bigr)^2=\prod_{i=1}^{k}\cos^2\theta_i ,
\]
with \(Q_C,Q_E\) orthonormal bases and \(\theta_i\) the principal angles; \(\ov\) does not depend on
orientations or on the choice of bases.

For an oriented plane with Pl\"ucker representative \(\xi=\sum_Ip_Ie_I\) set
\(\Partpm(C)=\bigl(\sum_Ip_I\bigr)^2/\sum_Ip_I^2\); on \(\Gr_{>0}(k,n)\), where all \(p_I\) may be taken
positive, this is the participation ratio \(\Part\) of \cite{PPCP}.  The following facts are imported
from \cite{PPCP}, whose numbering we use.

\begin{itemize}
\item[(P1)] (\cite[Proposition~2 and Corollary~10]{PPCP})
  \(\Partpm(C)=\Phi_k(\widehat\xi_C)^2\), where \(\Phi_k=\sum_{|I|=k}e_I\) is the all-ones Pl\"ucker
  \(k\)-form.
\item[(P2)] (\cite[Lemma~3]{PPCP}) \(\Phi_{2m}=\Omega^m/m!\) and
  \(\Phi_{2m+1}=\eta\wedge\Omega^m/m!\), where \(\Omega=\sum_{i<j}e_i\wedge e_j\) and
  \(\eta=\sum_ie_i\).  The matrix of \(\Omega\) is the \emph{sign kernel}
  \(A_{ij}=\operatorname{sgn}(j-i)\in\{0,\pm1\}\), i.e.\ \(\Omega(u,v)=u^{\mathsf T}Av\).
\item[(P3)] (the Pfaffian evaluation in the proof of \cite[Lemma~6]{PPCP}) For a two-form \(\Theta\) and a unit
  simple \(2m\)-vector \(\xi\) spanning a plane \(P\) with orthonormal oriented basis \(Q\),
  \(\langle\Theta^m/m!,\xi\rangle=\Pf(\Theta|_P)=\Pf(Q^{\mathsf T}\Theta Q)\).
\item[(P4)] (\cite[Lemmas~4 and~5]{PPCP}) With
  \(c_r=(\cos((2r-1)j\pi/n))_j\), \(s_r=(\sin((2r-1)j\pi/n))_j\),
  \[
    Ac_r=-\sigma_rs_r,\quad As_r=\sigma_rc_r,\qquad
    \sigma_r=\cot\frac{(2r-1)\pi}{2n},\quad r=1,\dots,\lfloor n/2\rfloor,
  \]
  and \(A(1,-1,1,\dots)=0\) for odd \(n\); the \(c_r,s_r\) are pairwise orthogonal of equal length
  \(\sqrt{n/2}\) and, with the kernel, span \(\R^n\).  Likewise, with \(P=I-\eta\eta^{\mathsf T}/n\) and
  \(A'=PAP\), \(c'_r=(\cos(2\pi rj/n))_j\), \(s'_r=(\sin(2\pi rj/n))_j\),
  \[
    A'c'_r=-\mu_rs'_r,\quad A's'_r=\mu_rc'_r,\qquad
    \mu_r=\cot\frac{r\pi}{n},\quad r=1,\dots,\lfloor(n-1)/2\rfloor,
  \]
  \(A'\eta=0\).  Both cotangent families are strictly decreasing and positive.
\item[(P5)] (inequality argument in the proof of \cite[Lemma~8]{PPCP}) If \(Q\not\subset\eta^\perp\) there is an
  orthonormal basis \(q_1,\dots,q_k\) of \(Q\) with \(q_2,\dots,q_k\in\eta^\perp\), and then
  \((\eta\wedge\alpha)(q_1,\dots,q_k)=\langle\eta,q_1\rangle\,\alpha(q_2,\dots,q_k)\).
\item[(P6)] (\cite[Lemma~11]{PPCP}; \cite{Karp2018}) The \emph{cyclic Fourier plane}
  \begin{equation}\label{eq:Edef}
    E=\operatorname{span}(c_1,s_1,\dots,c_m,s_m)\ (k=2m),
    \qquad
    E=\operatorname{span}(\eta,c'_1,s'_1,\dots,c'_m,s'_m)\ (k=2m+1)
  \end{equation}
  has all Pl\"ucker coordinates nonzero of one common sign, proportional to the regular chord products
  \(\prod_{a<b}2\sin\bigl(\pi(i_b-i_a)/n\bigr)\); hence \(E\in\Gr_{>0}(k,n)\), and it is the regular
  cyclic point.  Its participation is
  \(\Part(E)=\prod_{r\le m}\sigma_r^2\) (even \(k\)) and \(n\prod_{r\le m}\mu_r^2\) (odd \(k\)).
\end{itemize}

\begin{remark}[what the results depend on]\label{rem:P6scope}
Only the \emph{value} \(\Part(E)\) and the fact that \(E\) is the top eigenline of the compound are used
in Theorem~\ref{thm:main}.  The positivity used in Proposition~\ref{prop:openness} is the minor formula of
\cite[Lemma~11]{PPCP}, and the \emph{name} ``regular cyclic point'' is that paper's
identification of \(E\) with the positive cyclic fixed point of \cite[Theorem~1.1]{Karp2018}.  Reading
\eqref{eq:Edef} as the \emph{definition} of \(E\) changes nothing below.
\end{remark}

Two standard facts are used and are not proved here.

\begin{itemize}
\item[(S1)] Compound matrices: if \(T\in\C^{n\times n}\) is diagonalizable with eigenbasis
  \(v_1,\dots,v_n\), \(Tv_i=\lambda_iv_i\), then the \(\binom nk\) vectors \(v_S=\wedge_{i\in S}v_i\)
  form a basis of \(\wedge^k\C^n\) and \((\wedge^kT)v_S=\bigl(\prod_{i\in S}\lambda_i\bigr)v_S\); if the
  \(v_i\) are orthonormal so are the \(v_S\).  The matrix of \(\wedge^kT\) in the basis \((e_I)\) is the
  \(k\)-th compound \(C_k(T)=(\det T_{I,J})_{I,J}\).  See Bhatia \cite{Bhatia}, \S I.5; in exactly this
  form (eigenvalues \emph{and} eigenvectors of \(\wedge^kT\)) see also
  Bar-Shalom--Dalin--Margaliot \cite{BDM}, Proposition~1.
\item[(S2)] Principal angles: the singular values of \(Q_C^{\mathsf T}Q_E\) are
  \(\cos\theta_1,\dots,\cos\theta_k\in[0,1]\) (Bj\"orck--Golub \cite{BG}), and for equidimensional
  subspaces the singular values of \(\Pi_C-\Pi_E\) are the \(\sin\theta_i\), so that
  \(\norm{\Pi_C-\Pi_E}_{\mathrm{op}}=\sin\theta_{\max}\) (Stewart--Sun \cite{StewartSun},
  Theorem~I.5.5).
\end{itemize}

\section{Participation as a compound quadratic form}\label{sec:compound}

\begin{lemma}[compound form]\label{lem:compound}
Let \(k=2m\) and let \(\Theta\) be any real skew \(n\times n\) matrix.  For an oriented \(k\)-plane
\(C\) with orthonormal basis \(Q\) and arbitrary basis \(M\),
\[
  \Bigl\langle \frac{\Theta^m}{m!},\widehat\xi_C\Bigr\rangle^2
  =\Pf\bigl(Q^{\mathsf T}\Theta Q\bigr)^2
  =\det\bigl(Q^{\mathsf T}\Theta Q\bigr)
  =\frac{\det\bigl(M^{\mathsf T}\Theta M\bigr)}{\det\bigl(M^{\mathsf T}M\bigr)}
  =\bigl\langle\widehat\xi_C,\;C_k(\Theta)\,\widehat\xi_C\bigr\rangle .
\]
In particular, with \(\Theta=A\) and (P1)--(P2),
\begin{equation}\label{eq:evenform}
  \Partpm(C)=\bigl\langle\widehat\xi_C,\;C_{2m}(A)\,\widehat\xi_C\bigr\rangle
  \qquad\text{for every real \(2m\)-plane \(C\).}
\end{equation}
\end{lemma}

\begin{proof}
The first equality is (P3), the second is \(\Pf^2=\det\).  For the third, write \(M=QR\) with \(R\)
invertible: \(\det(M^{\mathsf T}\Theta M)=\det(R)^2\det(Q^{\mathsf T}\Theta Q)\) and
\(\det(M^{\mathsf T}M)=\det(R)^2\).  For the fourth, apply Cauchy--Binet twice:
\(\det(M^{\mathsf T}\Theta M)=\sum_I\det(M_I)\sum_J\det(\Theta_{I,J})\det(M_J)\), which is the quadratic
form of \(C_k(\Theta)\) on the unnormalized Pl\"ucker vector; divide by \(\det(M^{\mathsf T}M)\).
\end{proof}

\begin{lemma}[spectrum of the even compound]\label{lem:gap}
Let \(\Theta\) be real skew with nonzero eigenvalues \(\pm i\tau_1,\dots,\pm i\tau_p\),
\(\tau_1>\tau_2>\dots>\tau_p>0\), and \(z=n-2p\) zero eigenvalues, with orthonormal eigenvectors
\(u_r\pm iv_r\) normalized so that \(\Theta u_r=-\tau_rv_r\), \(\Theta v_r=\tau_ru_r\) (equivalently
\(u_r^{\mathsf T}\Theta v_r=\tau_r>0\)).  Let \(1\le m\le p\), \(k=2m\), and \(B=C_{2m}(\Theta)\).  Put
\(\rho_\Theta=\tau_{m+1}/\tau_m\), with \(\rho_\Theta:=0\) if \(m=p\).  Then:
\begin{enumerate}
\item \(B\) is real symmetric.
\item The eigenvalues of \(B\) are the products \(\lambda_S=\prod_{s\in S}\lambda_s\) over
      \(2m\)-element sub-multisets \(S\) of the eigenvalue list, with orthonormal eigenvectors \(v_S\).
      Writing \(a_r\in\{0,1,2\}\) for the number of \(\pm i\tau_r\) in \(S\) and \(b\) for the number of
      \(-i\tau_r\) in \(S\): if \(S\) meets the kernel then \(\lambda_S=0\); otherwise
      \(\sum_ra_r=2m\) and \(\lambda_S=(-1)^{b+m}\prod_r\tau_r^{a_r}\in\R\).
\item \(\lambda_1:=\prod_{r\le m}\tau_r^2\) is an eigenvalue, attained exactly by
      \(S_{\mathrm{top}}=\{\pm i\tau_r: r\le m\}\), and its eigenline is the (real) Pl\"ucker line of
      \(E_\Theta=\operatorname{span}(u_1,v_1,\dots,u_m,v_m)\).
\item \emph{(Gap.)}  \(\lambda_S\le|\lambda_S|\le\rho_\Theta\lambda_1\) for every
      \(S\ne S_{\mathrm{top}}\).  In particular \(\lambda_1\) is \textbf{simple}.  If \(m<p\), the value
      \(\rho_\Theta\lambda_1\) is attained exactly by the two \emph{mixed} subsets
      \(\{\pm i\tau_r:r<m\}\cup\{+i\tau_m,-i\tau_{m+1}\}\) and
      \(\{\pm i\tau_r:r<m\}\cup\{-i\tau_m,+i\tau_{m+1}\}\), so it has multiplicity exactly \(2\), and
      \(-\rho_\Theta\lambda_1\) occurs with multiplicity \(2\) as well.  If \(m=p\), every
      \(S\ne S_{\mathrm{top}}\) meets the kernel, so \(B=\lambda_1\,\widehat\xi\widehat\xi^{\mathsf T}\)
      with \(\widehat\xi\) the unit Pl\"ucker vector of \(E_\Theta\), and the second largest eigenvalue
      is \(0\), of multiplicity \(\binom{n}{2m}-1\).
\end{enumerate}
\end{lemma}

\begin{proof}
A real skew matrix is normal, hence unitarily diagonalizable over \(\C\); the vectors
\((u_r\pm iv_r)/\sqrt2\) together with an orthonormal basis of \(\ker\Theta\) form an orthonormal
eigenbasis of \(\C^n\).  This is the hypothesis (S1) requires.

(i) \(C_k(\Theta)^{\mathsf T}=C_k(\Theta^{\mathsf T})=C_k(-\Theta)=(-1)^kC_k(\Theta)=C_k(\Theta)\) since
\(k\) is even; the entries are real.

(ii) is (S1) together with the sign bookkeeping
\(i^{2m-b}(-i)^b=i^{2m}(-1)^b=(-1)^{m+b}\).

(iii) The occupancy vector of \(S_{\mathrm{top}}\) is \(a^*=(2,\dots,2,0,\dots,0)\) with \(b=m\), so the
sign is \(+\) and \(\lambda_{S_{\mathrm{top}}}=\prod_{r\le m}\tau_r^2\).  Its eigenvector is
\[
  v_{S_{\mathrm{top}}}=\bigwedge_{r\le m}(u_r+iv_r)\wedge(u_r-iv_r)=(-2i)^m\bigwedge_{r\le m}u_r\wedge v_r ,
\]
which spans the same complex line as the \emph{real} vector \(\bigwedge_{r\le m}u_r\wedge v_r\), the
Pl\"ucker line of \(E_\Theta\).  (For odd \(m\) the normalized wedge itself is \(i^m\) times a real
vector; it is the \emph{line} that is real, and that is all that is used.)

(iv) If \(S\) meets the kernel then \(\lambda_S=0\le\rho_\Theta\lambda_1\).  Assume \(S\) avoids the
kernel and \(a\ne a^*\), where \(a\) is the occupancy vector, \(\sum_ra_r=2m\), \(a_r\in\{0,1,2\}\).
Then some \(r\le m\) has \(a_r\le1\) and some \(s>m\) has \(a_s\ge1\): otherwise \(a_r=2\) for all
\(r\le m\) already exhausts the budget \(2m\) and forces \(a=a^*\).  (If \(m=p\) there is no such \(s\),
which is the last clause of (iv).)  Fix any such pair \((r,s)\); it is a choice, not canonical, and the
equality analysis below forces that choice to be \((m,m+1)\).  Hence \(a'=a+e_r-e_s\) is again feasible,
and
\begin{equation}\label{eq:chain}
  \prod_r\tau_r^{a_r}=\frac{\tau_s}{\tau_r}\prod_r\tau_r^{a'_r}
  \;\le\;\frac{\tau_{m+1}}{\tau_m}\prod_r\tau_r^{a'_r}
  \;\le\;\frac{\tau_{m+1}}{\tau_m}\,\lambda_1 ,
\end{equation}
where the first inequality uses \(\tau_r\ge\tau_m\) (as \(r\le m\)) and \(\tau_s\le\tau_{m+1}\) (as
\(s>m\)), and the second is the log-majorization bound
\begin{align}
  \sum_r a'_r\log\tau_r
  &=\sum_{r\le m}a'_r\log\tau_r+\sum_{s>m}a'_s\log\tau_s \nonumber\\
  &\le \sum_{r\le m}a'_r\log\tau_r+\Bigl(\sum_{s>m}a'_s\Bigr)\log\tau_{m+1} \label{eq:maj1}\\
  &\le \sum_{r\le m}a'_r\log\tau_r+\Bigl(2m-\sum_{r\le m}a'_r\Bigr)\log\tau_m \label{eq:maj2}\\
  &\le \sum_{r\le m}2\log\tau_r=\log\lambda_1 , \label{eq:maj3}
\end{align}
using \(\tau_s\le\tau_{m+1}<\tau_m\le\tau_r\) for \(s>m\), \(r\le m\), and
\(\sum_{s>m}a'_s=2m-\sum_{r\le m}a'_r\ge0\).  This proves the gap, and \(\rho_\Theta<1\) gives
simplicity of \(\lambda_1\).

For the equality case, suppose \(m<p\) and \(\prod_r\tau_r^{a_r}=\rho_\Theta\lambda_1\).  Then
\emph{both} inequalities in \eqref{eq:chain} are equalities.

\emph{First.}  \(\tau_s/\tau_r=\tau_{m+1}/\tau_m\) with \(r\le m<s\) forces \(\tau_r=\tau_m\) and
\(\tau_s=\tau_{m+1}\), i.e.\ \(r=m\) and \(s=m+1\) --- for the pair \((r,s)\) fixed above --- because the
family \(\tau_1>\dots>\tau_p>0\) is strictly decreasing.

\emph{Second.}  \(\prod_r\tau_r^{a'_r}=\lambda_1\) forces \(a'=a^*\).  Indeed, equality in
\eqref{eq:maj1} forces \(a'_s=0\) for every \(s>m+1\), since \(\tau_s<\tau_{m+1}\) strictly there.
Equality in \eqref{eq:maj2} then forces \(\sum_{s>m}a'_s=0\), because \(\log\tau_{m+1}<\log\tau_m\)
strictly and the common coefficient \(\sum_{s>m}a'_s\) is nonnegative; hence \(a'_s=0\) for
\emph{every} \(s>m\).  With \(\sum_{r\le m}a'_r=2m\) and \(a'_r\le2\) this gives \(a'_r=2\) for all
\(r\le m\), which is \(a'=a^*\) (and equality in \eqref{eq:maj3}).

Combining, \(a=a'-e_m+e_{m+1}=a^*-e_m+e_{m+1}\): the four subsets with that occupancy vector are
\(\{\pm i\tau_r:r<m\}\cup\{\varepsilon_1i\tau_m,\varepsilon_2i\tau_{m+1}\}\),
\(\varepsilon_1,\varepsilon_2\in\{\pm\}\).  Among them the sign \((-1)^{b+m}\) is \(+\) for the two
mixed choices (\(b=m\)) and \(-\) for \(\{+i\tau_m,+i\tau_{m+1}\}\) (\(b=m-1\)) and
\(\{-i\tau_m,-i\tau_{m+1}\}\) (\(b=m+1\)).  Hence \(\rho_\Theta\lambda_1\) and \(-\rho_\Theta\lambda_1\)
each have multiplicity exactly \(2\).
\end{proof}

\begin{remark}[\(\rho\), not \(\rho^2\)]\label{rem:notrhosq}
The ``obvious'' competitor --- exchange the entire \(m\)-th pair for the \((m+1)\)-st, i.e.\
\(a=a^*-2e_m+2e_{m+1}\) --- has eigenvalue \(\rho_\Theta^2\lambda_1\), strictly smaller.  The
second-largest eigenvalue comes from the two \emph{mixed} exchanges, and it is exactly what fixes the
constant \(K=1/(1-\rho)\).  Replacing \(\rho\) by \(\rho^2\) gives a strictly smaller (false) constant;
see control (g2) of Appendix~\ref{sec:evidence}, where \(1/(1-\rho^2)\) is violated on the sharpness
curve at all \(28\) nontrivial pairs with \(n\le10\) and on \(1{,}822\) of the tested planes.
\end{remark}

\begin{lemma}[Rayleigh decomposition]\label{lem:rayleigh}
Let \(B\) be real symmetric with top eigenvalue \(\lambda_1\), simple, with unit eigenvector \(v\), and
every other eigenvalue \(\le\lambda_2\).  For every unit \(x\), with \(c^2=\langle x,v\rangle^2\),
\(\langle x,Bx\rangle\le\lambda_1c^2+\lambda_2(1-c^2)\).
\end{lemma}

\begin{proof}
Write \(x=\langle x,v\rangle v+y\) with \(y\perp v\), \(\norm y^2=1-c^2\); then
\(\langle x,Bx\rangle=\lambda_1c^2+\langle y,By\rangle\le\lambda_1c^2+\lambda_2\norm y^2\).
\end{proof}

This lemma is folklore and is used here as a step, not claimed as a result: it appears verbatim, with the
same proof, as Lemma~1 of Garber et al.\ \cite{Garber}, \S3.2 (their \(\varepsilon=\lambda_1-x^{\mathsf T}\Sigma x\)
and gap \((\lambda_1-\lambda_2)/\lambda_1=1-\rho\)).  It is \emph{not} the Davis--Kahan \(\sin\Theta\)
theorem, which bounds subspace rotation under a perturbation of the matrix rather than under a
Rayleigh-quotient deficit.

\begin{lemma}[the constant]\label{lem:constant}
For \(2\le k\le n-1\), with \(\alpha=(k-1)\pi/2n\) and \(\beta=(k+1)\pi/2n\),
\[
  \frac1{1-\rho_{k,n}}
  =\frac{\cot\alpha}{\cot\alpha-\cot\beta}
  =\frac{\cos\alpha\sin\beta}{\sin(\beta-\alpha)}
  =\frac{\tfrac12\bigl[\sin(\alpha+\beta)+\sin(\beta-\alpha)\bigr]}{\sin(\pi/n)}
  =\frac12\Bigl(1+\frac{\sin(k\pi/n)}{\sin(\pi/n)}\Bigr)=K_{k,n},
\]
and \(K_{1,n}=1=1/(1-\rho_{1,n})\).  Moreover \(K_{k,n}\ge1\) for \(1\le k\le n-1\), with equality
exactly at \(k\in\{1,n-1\}\), and \(K_{k,n}\le\bigl(\min(k,n-k)+1\bigr)/2\).
\end{lemma}

\begin{proof}
\(\cot\alpha-\cot\beta
=\dfrac{\cos\alpha\sin\beta-\cos\beta\sin\alpha}{\sin\alpha\sin\beta}
=\dfrac{\sin(\beta-\alpha)}{\sin\alpha\sin\beta}\), so
\[
  \frac{\cot\alpha}{\cot\alpha-\cot\beta}
  =\frac{\cos\alpha}{\sin\alpha}\cdot\frac{\sin\alpha\sin\beta}{\sin(\beta-\alpha)}
  =\frac{\cos\alpha\sin\beta}{\sin(\beta-\alpha)} .
\]
Here \(\alpha+\beta=k\pi/n\) and \(\beta-\alpha=\pi/n\), and
\(2\cos\alpha\sin\beta=\sin(\alpha+\beta)+\sin(\beta-\alpha)\), so the right-hand side is
\(\bigl[\sin(k\pi/n)+\sin(\pi/n)\bigr]/\bigl(2\sin(\pi/n)\bigr)=K_{k,n}\).  At \(k=n-1\), \(\cot\beta=\cot(\pi/2)=0\), so \(\rho=0\) and
\(K_{n-1,n}=\tfrac12(1+\sin((n-1)\pi/n)/\sin(\pi/n))=1\).  For \(k=1\) the convention \(\rho=0\) matches
\(K_{1,n}=1\).  Since \(\sin(k\pi/n)\ge\sin(\pi/n)\) on \(1\le k\le n-1\), \(K_{k,n}\ge1\), with
equality iff \(\sin(k\pi/n)=\sin(\pi/n)\), i.e.\ \(k\in\{1,n-1\}\).  Finally
\(|\sin(jx)|\le j|\sin x|\) by induction gives \(\sin(k\pi/n)\le k\sin(\pi/n)\), and
\(\sin(k\pi/n)=\sin((n-k)\pi/n)\le(n-k)\sin(\pi/n)\).
\end{proof}

\begin{remark}[why \(k\le n-1\)]\label{rem:kn}
The flagship's maximum theorem is stated for \(1\le k\le n\).  Here \(k=n\) is excluded, and the
exclusion is not cosmetic: \(K_{n,n}=\tfrac12(1+\sin(n\pi/n)/\sin(\pi/n))=\tfrac12<1\), so
\(K_{k,n}\ge1\) --- used in the odd case, \S\ref{sec:odd} --- fails there.  (The inequality itself is
vacuous at \(k=n\): \(\Gr(n,n)\) is a point and both sides vanish.)
\end{remark}

\section{The even case}\label{sec:even}

\begin{proof}[Proof of Theorem~\ref{thm:main} for even \(k=2m\), \(2\le k\le n-1\)]
By \eqref{eq:evenform}, \(\Partpm(C)=\langle\widehat\xi_C,B\widehat\xi_C\rangle\) with
\(B=C_{2m}(A)\).  Apply Lemma~\ref{lem:gap} with \(\Theta=A\): by (P4) its nonzero eigenvalues are
\(\pm i\sigma_r\) with \(\sigma_1>\dots>\sigma_{\lfloor n/2\rfloor}>0\), so \(\tau_r=\sigma_r\),
\(E_\Theta=E\) by \eqref{eq:Edef}, the top eigenvalue is
\(\lambda_1=\prod_{r\le m}\sigma_r^2=\Part(E)\) (P6) and it is simple with eigenline
\(\R\,\xi_E\), and every other eigenvalue is at most
\(\rho\lambda_1\), where
\[
  \rho=\frac{\sigma_{m+1}}{\sigma_m}
  =\frac{\cot\bigl((2m+1)\pi/2n\bigr)}{\cot\bigl((2m-1)\pi/2n\bigr)}
  =\frac{\cot\bigl((k+1)\pi/2n\bigr)}{\cot\bigl((k-1)\pi/2n\bigr)}=\rho_{k,n}.
\]
Lemma~\ref{lem:rayleigh} with \(x=\widehat\xi_C\) and \(c^2=\ov(C,E)\) gives
\[
  \Partpm(C)\le\lambda_1\bigl[\ov+\rho(1-\ov)\bigr],
  \qquad\text{that is,}\qquad
  (1-\rho)\bigl(1-\ov\bigr)\le1-\frac{\Partpm(C)}{\Part(E)} .
\]
Divide by \(1-\rho>0\) and use Lemma~\ref{lem:constant}.
\end{proof}

\section{The odd case: the \(\eta\)-contraction and the factor \(a\)}\label{sec:odd}

Let \(k=2m+1\), \(1\le k\le n-1\), \(\widehat\eta=\eta/\sqrt n\), \(A'=PAP\) with
\(P=I-\eta\eta^{\mathsf T}/n\).  For a \(k\)-plane \(C\) with orthonormal basis \(Q\):

\begin{itemize}
\item if \(Q\subset\eta^\perp\), then \(\Phi_k(\widehat\xi_C)=(\eta\wedge\Omega^m/m!)(q_1,\dots,q_k)=0\)
      because every \(\langle\eta,q_j\rangle=0\), so \(\Partpm(C)=0\);
\item otherwise take the adapted basis of (P5), set \(Q'=C\cap\eta^\perp=\operatorname{span}(q_2,\dots,q_k)\)
      (a \(2m\)-plane), \(a=\langle\widehat\eta,q_1\rangle^2=\norm{P_C\widehat\eta}^2\in(0,1]\), and
      \(E'=\operatorname{span}(c'_1,s'_1,\dots,c'_m,s'_m)\subset\eta^\perp\),
      \(\ov'=\ov(Q',E')\).
\end{itemize}

Write \(\Part'(Q')=\bigl\langle\widehat\xi_{Q'},C_{2m}(A')\widehat\xi_{Q'}\bigr\rangle
=\det\bigl(Q'^{\mathsf T}A'Q'\bigr)\) for the participation-type quantity of the contracted
\(2m\)-plane, i.e.\ the quantity to which Lemma~\ref{lem:compound} applies with \(\Theta=A'\).

\begin{lemma}[\(\eta\)-contraction]\label{lem:contract}
With the notation above and \(Q\not\subset\eta^\perp\):
\[
  \text{(i)}\quad \Partpm(C)=n\,a\,\det\bigl(Q'^{\mathsf T}A'Q'\bigr)
  =n\,a\,\bigl\langle\widehat\xi_{Q'},C_{2m}(A')\widehat\xi_{Q'}\bigr\rangle,
  \qquad
  \text{(ii)}\quad \ov(C,E)=a\cdot\ov' .
\]
\end{lemma}

\begin{proof}
(i) By (P1), (P2), (P5),
\(\Phi_k(\widehat\xi_C)=\langle\eta,q_1\rangle\,(\Omega^m/m!)(q_2,\dots,q_k)
=\langle\eta,q_1\rangle\Pf(Q'^{\mathsf T}AQ')\) using (P3) on the \(2m\)-plane \(Q'\).  Since
\(Q'\subset\eta^\perp\) we have \(PQ'=Q'\), hence \(Q'^{\mathsf T}AQ'=Q'^{\mathsf T}A'Q'\).  Square, use
\(\langle\eta,q_1\rangle^2=na\), and apply Lemma~\ref{lem:compound} with \(\Theta=A'\).

(ii) Take \(e_0=\widehat\eta\) and an orthonormal basis \(e_1,\dots,e_{2m}\) of \(E'\subset\eta^\perp\),
so that \(\langle\widehat\xi_C,\widehat\xi_E\rangle=\det(\langle q_i,e_j\rangle)_{i,j}\).  Rows
\(i\ge2\) have \(\langle q_i,\widehat\eta\rangle=0\), so the matrix is block triangular with corner entry
\(\langle q_1,\widehat\eta\rangle\) and lower block the Gram matrix of \(Q'\) against \(E'\), whose
determinant is \(\pm\langle\widehat\xi_{Q'},\widehat\xi_{E'}\rangle\).  Square.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} for odd \(k=2m+1\)]
If \(C\subset\eta^\perp\) then \(\Partpm(C)=0\); also \(\ov(C,E)=0\), since \(\eta\in E\) is orthogonal
to \(C\) and so one principal cosine vanishes.  The claim reads \(1\le K_{k,n}\), true by
Lemma~\ref{lem:constant}.

Otherwise apply Lemma~\ref{lem:gap} to \(\Theta=A'\) restricted to \(\eta^\perp\): by (P4) its nonzero
eigenvalues are \(\pm i\mu_r\), strictly ordered, so \(\lambda'_1=\prod_{r\le m}\mu_r^2\) is simple with
eigenline \(\R\,\xi_{E'}\), the gap ratio is
\(\mu_{m+1}/\mu_m=\cot\bigl((m+1)\pi/n\bigr)/\cot(m\pi/n)=\rho_{k,n}\), and \(\Part(E)=n\lambda'_1\)
(P6).  Lemma~\ref{lem:rayleigh} and Lemma~\ref{lem:contract}(i) give
\[
  \frac{\Partpm(C)}{\Part(E)}\;\le\;a\bigl[1-(1-\rho)(1-\ov')\bigr].
\]
Hence, with \(K=K_{k,n}\), using \(K(1-\rho)=1\) and \(K\ge1\) (Lemma~\ref{lem:constant}) and
\(0\le a\le1\),
\begin{align*}
  K\Bigl(1-\frac{\Partpm(C)}{\Part(E)}\Bigr)
  &\;\ge\;K\bigl[(1-a)+a(1-\rho)(1-\ov')\bigr]
  \;=\;K(1-a)+a(1-\ov')\\
  &\;\ge\;(1-a)+a(1-\ov')
  \;=\;1-a\,\ov'
  \;=\;1-\ov(C,E),
\end{align*}
the last step by Lemma~\ref{lem:contract}(ii).  For \(m=0\) (\(k=1\)) the compound is trivial,
\(\Partpm(C)=na\), \(\ov=a\), \(K=1\), and the relation is an identity.
\end{proof}

\begin{remark}[the factor a naive contraction misses]\label{rem:afactor}
``Contract by \(\eta\) and run the even argument on \(\eta^\perp\)'' is literally correct only for planes
containing \(\eta\) (\(a=1\)).  For a general plane the factor \(a=\norm{P_C\widehat\eta}^2\) enters both
sides --- \(\Partpm=n\,a\,\Part'(Q')\) and \(\ov=a\,\ov'\) --- and the chain closes only because the
\(\eta\)-deficit \(1-a\) is absorbed with coefficient \(K\ge1\).  Quantitatively the slack is
\(K\bigl(1-\Partpm/\Part(E)\bigr)-\bigl(1-\ov\bigr)\ge(K-1)(1-a)\ge0\): every \(a<1\) strictly loses when
\(K>1\), so an approach to equality must have \(a\to1\).
\end{remark}

\section{Sharpness}\label{sec:sharp}

\begin{proposition}[the extremal curve]\label{prop:curve}
Let \(2\le k\le n-2\).  Write \((u_r,v_r)\) for the normalized pair \((c_r,s_r)\) (even \(k\)) or
\((c'_r,s'_r)\) (odd \(k\)), so \(u_r^{\mathsf T}\Theta v_r=\tau_r>0\) with \(\Theta=A\) resp.\ \(A'\).
For \(t\in(0,\pi/2]\) let \(C(t)\) be spanned by the basis of \(E\) with the \(m\)-th pair replaced by
\[
  x=\cos t\,u_m+\sin t\,y_1,\qquad y=\cos t\,v_m+\sin t\,y_2,
\]
where \((y_1,y_2)\) is an orthonormal basis of \(\operatorname{span}(u_{m+1},v_{m+1})\) (for odd \(k\),
\(\eta\) stays in the plane), and set \(\varepsilon=y_1^{\mathsf T}\Theta y_2/\tau_{m+1}\in\{\pm1\}\)
(the \emph{phase}).  Then
\[
  \frac{\Partpm(C(t))}{\Part(E)}=\bigl(\cos^2t+\varepsilon\rho\sin^2t\bigr)^2,
  \qquad
  \ov(C(t),E)=\cos^4t .
\]
Consequently, with \(X=\cos^2t\in[0,1)\), the ratio
\(R(t)=\bigl(1-\ov\bigr)/\bigl(1-\Partpm/\Part(E)\bigr)\) equals
\[
  R_+(t)=\frac{1+X}{(1-\rho)\bigl(1+X+\rho(1-X)\bigr)}\quad(\varepsilon=+1),
\]
\[
  R_-(t)=\frac{1+X}{(1+\rho)\bigl(1+X-\rho(1-X)\bigr)}\quad(\varepsilon=-1).
\]
\(R_+\) is strictly increasing in \(X\), stays \(<K_{k,n}\) on \(t\in(0,\pi/2]\), equals
\(1/(1-\rho^2)\) at \(t=\pi/2\), and \(R_+(t)\to K_{k,n}\) as \(t\downarrow0\), with
\(K_{k,n}-R_+(t)=\tfrac12K_{k,n}\rho\sin^2t+O(t^4)\).  The wrong phase has
\(\sup_tR_-(t)=1/(1-\rho^2)<K_{k,n}\) and \(R_-(t)\to1/(1+\rho)<1\) as \(t\downarrow0\).
\end{proposition}

\begin{proof}
Cross terms vanish: \(\Theta\) preserves each singular-pair span and the spans are mutually orthogonal
(P4), so \(u_m^{\mathsf T}\Theta y_j=y_j^{\mathsf T}\Theta v_m=0\), whence
\[
  x^{\mathsf T}\Theta y=\cos^2t\,\tau_m+\sin^2t\,y_1^{\mathsf T}\Theta y_2
  =\cos^2t\,\tau_m+\varepsilon\sin^2t\,\tau_{m+1}.
\]
The pair \((x,y)\) is orthonormal and orthogonal to the other pairs, so
\(\Pf(\Theta|_{C(t)\cap\eta^\perp})=\prod_{r<m}\tau_r\cdot(\cos^2t\,\tau_m+\varepsilon\sin^2t\,\tau_{m+1})\);
square and divide by \(\lambda_1=\prod_{r\le m}\tau_r^2\) (for odd \(k\), \(a=1\) and the factor \(n\)
cancels).  The Gram matrix of the two bases is block diagonal with an identity block, a \(1\) for
\(\eta\) in the odd case, and the block \(\operatorname{diag}(\cos t,\cos t)\), so
\(\langle\widehat\xi_{C(t)},\widehat\xi_E\rangle=\cos^2t\) and \(\ov=\cos^4t\).  The closed forms for
\(R_\pm\) follow from \(1-X^2=(1-X)(1+X)\) and
\(1-\bigl(X+\varepsilon\rho(1-X)\bigr)^2=(1-X)\bigl(1-\varepsilon\rho\bigr)\bigl(1+X+\varepsilon\rho(1-X)\bigr)\)
divided out; monotonicity in \(X\) and the two limits are immediate, and the second-order expansion
follows from \(X=1-\sin^2 t\).
\end{proof}

\begin{remark}[which phase is ``correct'']\label{rem:phase}
What matters is the orientation of the target pair for \(\Theta\).  Both \((y_1,y_2)=(v_{m+1},-u_{m+1})\)
and \((u_{m+1},v_{m+1})\) give \(\varepsilon=+1\); \((v_{m+1},+u_{m+1})\) gives \(\varepsilon=-1\).  In
Pl\"ucker coordinates the first-order deviation from \(\xi_E\) lands in the \(+\rho\lambda_1\)
eigenspace in the first case and in the \(-\rho\lambda_1\) eigenspace in the second; the
\(\rho^2\lambda_1\) eigenvector enters only at second order.  Explicitly,
\(\xi_{C(t)}=\cos^2t\,\xi_E\mp\cos t\sin t\,w_\pm+\sin^2t\,\xi_{E_{m+1}}\) in the unnormalized wedges of
the same basis vectors.
\end{remark}

\begin{lemma}[the second eigenspace misses the decomposable cone]\label{lem:equality}
Let \(\Theta\) be as in Lemma~\ref{lem:gap}, with \(1\le m<p\), and put
\(\xi'=\bigwedge_{r<m}u_r\wedge v_r\) (an empty wedge, i.e.\ the scalar \(1\), when \(m=1\)), so that
\(\xi_{E_\Theta}=\xi'\wedge(u_m\wedge v_m)\).  Write
\[
  P=u_m\wedge u_{m+1}+v_m\wedge v_{m+1},
  \qquad
  Q=v_m\wedge u_{m+1}-u_m\wedge v_{m+1}.
\]
\begin{enumerate}
\item The \(+\rho_\Theta\lambda_1\) eigenspace of \(B=C_{2m}(\Theta)\) is
      \(\operatorname{span}_\R\bigl(\xi'\wedge P,\ \xi'\wedge Q\bigr)\).
\item Let \(w\) be a unit vector of that eigenspace and let \(c,s\in\R\) with \(s\ne0\).  Then
      \(\xi=c\,\widehat\xi_{E_\Theta}+s\,w\) is \textbf{not} decomposable.  More precisely
      \(\{v\in V:\ v\wedge\xi=0\}=\operatorname{span}(u_r,v_r:r<m)\), of dimension \(2(m-1)<2m\),
      where \(V\) is the ambient space of \(\Theta\) (\(\R^n\) in the even case, \(\eta^\perp\) in
      the odd application of Corollary~\ref{cor:equality}), whereas a nonzero decomposable
      \(2m\)-vector \(z_1\wedge\cdots\wedge z_{2m}\) has such a kernel of dimension exactly \(2m\):
      it contains \(\operatorname{span}(z_1,\dots,z_{2m})\), and extending \(z_1,\dots,z_{2m}\) to a
      basis shows that \(z\wedge\xi\ne0\) for every \(z\) outside that span.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The eigenvectors of \(\Theta\) are \(u_r\pm iv_r\) for \(\pm i\tau_r\), and
\((u_r+iv_r)\wedge(u_r-iv_r)=-2i\,u_r\wedge v_r\), while
\[
  (u_m+iv_m)\wedge(u_{m+1}-iv_{m+1})
  =\bigl(u_m\wedge u_{m+1}+v_m\wedge v_{m+1}\bigr)+i\bigl(v_m\wedge u_{m+1}-u_m\wedge v_{m+1}\bigr)
  =P+iQ .
\]
So the two mixed subsets of Lemma~\ref{lem:gap}(iv) have eigenvectors
\((-2i)^{m-1}\,\xi'\wedge(P\pm iQ)\).  The vectors \(\xi'\wedge P\) and \(\xi'\wedge Q\) are real, nonzero
and orthogonal (each of norm \(\sqrt2\)), and they span the same complex plane; since \(B\) is real
symmetric and \(\rho_\Theta\lambda_1\) has multiplicity exactly \(2\) by Lemma~\ref{lem:gap}(iv), the real
eigenspace is their real span.

(ii) Put \(W'=\operatorname{span}(u_r,v_r:r<m)\) and \(V_4=\operatorname{span}(u_m,v_m,u_{m+1},v_{m+1})\);
these are orthogonal, and \(\xi'\) is the (unit, decomposable) volume element of \(W'\).  Writing
\(w=\bigl(\alpha\,\xi'\wedge P+\delta\,\xi'\wedge Q\bigr)/\sqrt2\) with \(\alpha^2+\delta^2=1\), we get
\(\xi=\xi'\wedge\beta\) with \(\beta\in\wedge^2V_4\); in the orthonormal basis
\((e_1,e_2,e_3,e_4)=(u_m,v_m,u_{m+1},v_{m+1})\) of \(V_4\),
\[
  \beta=c\,e_{12}+\frac{s\alpha}{\sqrt2}\bigl(e_{13}+e_{24}\bigr)
        +\frac{s\delta}{\sqrt2}\bigl(e_{23}-e_{14}\bigr),
\]
\[
  \tfrac12\,\beta\wedge\beta=\beta_{12}\beta_{34}-\beta_{13}\beta_{24}+\beta_{14}\beta_{23}
  =-\frac{s^2}{2}\bigl(\alpha^2+\delta^2\bigr)=-\frac{s^2}{2},
\]
which is nonzero because \(s\ne0\).  Hence \(\beta\), viewed as a two-form on \(V_4\), has rank \(4\), so
\(\{v\in V_4: v\wedge\beta=0\}=0\).

Now decompose \(v=v'+v_4+v''\) along \(W'\oplus V_4\oplus(W'\oplus V_4)^\perp\).  Then \(v'\wedge\xi'=0\),
so \(v\wedge\xi=\pm\,\xi'\wedge(v_4\wedge\beta)\pm v''\wedge\xi'\wedge\beta\), and the two terms lie in the
distinct summands \(\wedge^{2m-2}W'\otimes\wedge^3V_4\) and
\(\wedge^{2m-2}W'\otimes\wedge^2V_4\otimes\wedge^1(W'\oplus V_4)^\perp\) of \(\wedge^{2m+1}\R^n\); so
\(v\wedge\xi=0\) forces both to vanish, i.e.\ \(v_4\wedge\beta=0\) and \(v''=0\), i.e.\ \(v\in W'\).
Conversely \(W'\) annihilates \(\xi\).  Finally, if a nonzero \(2m\)-vector is decomposable with span \(U\),
then \(v\wedge\xi=0\) exactly for \(v\in U\), a space of dimension \(2m\); since \(2(m-1)<2m\), \(\xi\) is
not decomposable.
\end{proof}

\begin{remark}[why the \(k=2\) test does not extend]\label{rem:wedgesquare}
For \(m=1\) the vector \(\xi\) of Lemma~\ref{lem:equality} has \(\xi\wedge\xi=-s^2\,e_{1234}\ne0\), which
is the classical decomposability test in \(\wedge^2\R^n\) and is the argument used for \(k=2\).  For
\(m\ge2\) that test is vacuous: \(\xi\wedge\xi=\pm\,\xi'\wedge\xi'\wedge\beta\wedge\beta=0\) identically,
since \(\xi'\wedge\xi'=0\).  The kernel computation replaces it, and gives every \(m\) at once.
\end{remark}

\begin{corollary}[equality forces \(C=E\); candidate]\label{cor:equality}
Let \(2\le k\le n-2\) and let \(C\in\Gr(k,n)\) satisfy
\(1-\ov(C,E)=K_{k,n}\bigl(1-\Partpm(C)/\Part(E)\bigr)\).  Then \(C=E\).  Consequently, for
\(2\le k\le n-2\) the inequality of Theorem~\ref{thm:main} is strict at every \(C\ne E\).
\end{corollary}

\begin{proof}
The hypothesis \(k\le n-2\) is exactly what makes Lemma~\ref{lem:gap} applicable with \(m<p\): for even
\(k=2m\le n-2\) we get \(m+1\le n/2\), hence \(m<p=\lfloor n/2\rfloor\); for odd \(k=2m+1\le n-2\) we get
\(m+1\le(n-1)/2\), hence \(m<p'=\lfloor(n-1)/2\rfloor\), the number of nonzero singular pairs of \(A'\) on
\(\eta^\perp\).  Also \(K_{k,n}>1\) there, by Lemma~\ref{lem:constant}.

\emph{Even \(k=2m\).}  The proof in \S\ref{sec:even} derives the bound from Lemma~\ref{lem:rayleigh}
applied to \(x=\widehat\xi_C\) and \(B=C_{2m}(A)\), so equality in Theorem~\ref{thm:main} is equality
there.  Write \(x=c\,\widehat\xi_E+y\) with \(y\perp\widehat\xi_E\); equality means
\(\langle y,By\rangle=\rho\lambda_1\norm y^2\), and since every eigenvalue of \(B\) on
\(\widehat\xi_E^{\perp}\) is \(\le\rho\lambda_1\) with equality only on the two-dimensional
\(+\rho\lambda_1\) eigenspace (Lemma~\ref{lem:gap}(iv)), either \(y=0\) or \(y=s\,w\) with \(s\ne0\) and
\(w\) a unit vector of that eigenspace.  The second alternative is impossible: \(\widehat\xi_C\) is
decomposable, and Lemma~\ref{lem:equality}(ii) says no such combination is.  Hence \(y=0\),
\(\widehat\xi_C=\pm\widehat\xi_E\) and \(C=E\).

\emph{Odd \(k=2m+1\).}  Here \(m\ge1\).  If \(C\subset\eta^\perp\) then \(\ov=0\) and \(\Partpm(C)=0\), and
the asserted equality reads \(1=K_{k,n}>1\), false; so \(a>0\) and the chain of \S\ref{sec:odd} applies.
By Remark~\ref{rem:afactor} the slack is at least \((K_{k,n}-1)(1-a)\), so equality forces \(a=1\), i.e.\
\(\widehat\eta\in C\) and \(C=\R\eta\oplus Q'\) with \(Q'=C\cap\eta^\perp\) a \(2m\)-plane; then
\(\ov(C,E)=\ov'\) and equality in the same chain is equality in Lemma~\ref{lem:rayleigh} for
\(x=\widehat\xi_{Q'}\) and \(B'=C_{2m}(A')\) on \(\wedge^{2m}\eta^\perp\).  Lemma~\ref{lem:gap} applies to
\(\Theta=A'|_{\eta^\perp}\) with the same \(\rho=\rho_{k,n}\) (\S\ref{sec:odd}), so the even argument above,
run inside \(\eta^\perp\), gives \(\widehat\xi_{Q'}=\pm\widehat\xi_{E'}\), i.e.\ \(Q'=E'\) and
\(C=\R\eta\oplus E'=E\) by \eqref{eq:Edef}.
\end{proof}

\begin{proposition}[sharpness survives the restriction to \(\Gr_{>0}\)]\label{prop:openness}
Let \(2\le k\le n-2\).  Then
\[
  \sup\Bigl\{\frac{1-\ov(C,E)}{1-\Part(C)/\Part(E)}\;:\;C\in\Gr_{>0}(k,n),\ \Part(C)<\Part(E)\Bigr\}
  =K_{k,n},
\]
and the supremum is not attained.  In particular \(K_{k,n}\) is best possible already on the positive
Grassmannian.
\end{proposition}

\begin{proof}
\(\Gr_{>0}(k,n)\) is \emph{open} in \(\Gr(k,n)\): in a Pl\"ucker chart it is the intersection of the
finitely many strict inequalities \(\Delta_I/\Delta_{I_0}>0\), each a continuous function of the chart
coordinates.  By (P6), \(E\in\Gr_{>0}(k,n)\).  The curve \(t\mapsto C(t)\) of
Proposition~\ref{prop:curve} is continuous with \(C(0)=E\), so there is \(t_0=t_0(k,n)>0\) with
\(C(t)\in\Gr_{>0}(k,n)\) for \(0<t<t_0\).  On that range \(\Part=\Partpm\), the ratio equals \(R_+(t)\),
and \(R_+(t)\uparrow K_{k,n}\) as \(t\downarrow0\) while remaining \(<K_{k,n}\)
(Proposition~\ref{prop:curve}); Theorem~\ref{thm:main} bounds the ratio by \(K_{k,n}\) on all of
\(\Gr(k,n)\supseteq\Gr_{>0}(k,n)\).

Non-attainment: a plane \(C\) at which the ratio \emph{equals} \(K_{k,n}\) realizes equality in
Theorem~\ref{thm:main}, and by Corollary~\ref{cor:equality} the only such plane is \(C=E\), which the
constraint \(\Part(C)<\Part(E)\) excludes.  (The supremum is over a nonempty set, e.g.\ the points
\(C(t)\), \(0<t<t_0\).)
\end{proof}

The threshold \(t_0\) is not merely notional: the positivity of \(C(t)\) fails at coarse
angles, and exact ranges at a grid of angles are recorded in Appendix~\ref{sec:evidence}.

\begin{proposition}[identity cases]\label{prop:identity}
For \(k\in\{1,n-1\}\) one has \(\rho=0\), \(K_{k,n}=1\), and
\(1-\ov(C,E)=1-\Partpm(C)/\Part(E)\) exactly, for every \(k\)-plane \(C\).
\end{proposition}

\begin{proof}
Even \(k=n-1\) (so \(n\) is odd): here \(m=p\), so by Lemma~\ref{lem:gap}(iv)
\(C_{2m}(A)=\lambda_1\widehat\xi_E\widehat\xi_E^{\mathsf T}\) and
\(\Partpm(C)=\lambda_1\ov\).  Odd \(k=n-1\) (so \(n\) is even): the same holds for \(A'\) on
\(\eta^\perp\), giving \(\Part'(Q')=\lambda'_1\ov'\), hence
\(\Partpm(C)/\Part(E)=a\,\ov'=\ov\) by Lemma~\ref{lem:contract}.  For \(k=1\),
\(\Partpm(C)=na=n\,\ov\) and \(\Part(E)=n\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Part (1) is Proposition~\ref{prop:identity}, which also shows that no constant below \(1=K_{k,n}\)
works at \(k\in\{1,n-1\}\) (both sides are equal and positive off \(C=E\)).  Part (2) is
Proposition~\ref{prop:curve} together with Proposition~\ref{prop:openness}.
\end{proof}

\begin{remark}[scope of ``best possible'']\label{rem:scope}
Combining the two parts: \(K_{k,n}\) is the optimal constant for \emph{every} \(1\le k\le n-1\).  The
restriction \(2\le k\le n-2\) is needed only for the \emph{approached-but-not-attained} clause; at the
endpoints the optimal constant is attained everywhere.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:projector}]
With principal angles \(\theta_i\),
\(\ov=\prod_i\cos^2\theta_i\le\min_i\cos^2\theta_i=\cos^2\theta_{\max}\), so by (S2)
\(\norm{\Pi_C-\Pi_E}^2=\sin^2\theta_{\max}=1-\cos^2\theta_{\max}\le1-\ov\le
K_{k,n}\bigl(1-\Partpm/\Part(E)\bigr)\le K_{k,n}\varepsilon\).  The bound \(1\) is trivial for a
difference of orthogonal projectors.  The step \(\prod_i\cos^2\theta_i\le\min_i\cos^2\theta_i\) is lossy
whenever two principal angles are nonzero, which is why the coefficient is not claimed optimal.
\end{proof}

\begin{remark}[equality in Theorem~\ref{thm:main}]\label{rem:equality}
The equality case is characterized for every \(1\le k\le n-1\).  At the endpoints \(k\in\{1,n-1\}\) the
relation is the identity of Proposition~\ref{prop:identity}, so \emph{every} plane is an equality case.
For \(2\le k\le n-2\), equality holds exactly at \(C=E\), by Corollary~\ref{cor:equality}: equality in
Lemma~\ref{lem:rayleigh} forces \(\widehat\xi_C=c\,\widehat\xi_E+s\,w\) with \(w\) a unit vector of the
two-dimensional \(+\rho\lambda_1\) eigenspace, which for \(k=2\) is
\(\operatorname{span}(c_1\wedge c_2+s_1\wedge s_2,\;s_1\wedge c_2-c_1\wedge s_2)\), and
Lemma~\ref{lem:equality} rules out \(s\ne0\) because such a vector is never decomposable.  For \(k=2\)
that is the classical \(\widehat\xi_C\wedge\widehat\xi_C\ne0\) test; for \(k>2\) the test is vacuous and
the kernel computation of Lemma~\ref{lem:equality}(ii) replaces it (Remark~\ref{rem:wedgesquare}).  This
is a candidate argument like everything else here, and it is corroborated: the exact checks of
Appendix~\ref{sec:evidence} found no equality case other than \(C=E\) at any of the \(28\) pairs with
\(n\le10\) where the constant has content.
\end{remark}

\section{Prior art, and what is not claimed}\label{sec:priorart}

\paragraph{What is not claimed.}  No novelty.  Quantitative stability of comass maximizers, quantitative
forms of Wirtinger's inequality and its equality case, spectral-gap stability of Rayleigh maximizers, and
second-eigenvalue estimates for compound matrices are all adjacent literatures; a statement of this shape
may well be contained in one of them, in the same or a stronger form.  Nor is it claimed that
\(K_{k,n}\) is optimal for a different deficit (e.g.\ \(1-|\langle\xi_C,\xi_E\rangle|\) or
\(\norm{\Pi_C-\Pi_E}^2\)), that Corollary~\ref{cor:projector}'s coefficient is optimal, or that the
equality case for those other deficits is characterized.  (The equality case for the deficit used here
\emph{is} characterized, in Corollary~\ref{cor:equality}, as a proof candidate like everything
else.)

\paragraph{What was searched.}  A literature search (September 2026) covering
quantitative stability of calibrated planes, quantitative Wirtinger rigidity, spectral-gap stability of
Rayleigh maximizers, second-eigenvalue estimates for compound matrices, and extremal problems on the
positive Grassmannian found no statement of the shape of Theorem~\ref{thm:main}, and no source in which
the second eigenvalue of the compound of a skew matrix is identified.  What it did find, and what is
therefore \emph{not} claimed here:

\emph{The inequality and its equality case.}  The maximum value \(\sigma_1\cdots\sigma_m\) and the
equality case are Wirtinger's inequality.  Federer~\cite{Federer}, \S1.8.2 (p.~40), proves it for the
K\"ahler form, with its equality case (the comass of the \(\mu\)-th power of the K\"ahler form is
\(\mu!\)); the value \(\sigma_1\cdots\sigma_m\) for a two-form with unequal singular values follows by
the same normal-form argument, which is carried out by exactly the block-diagonalization used here in
Bangert--Katz--Shnider--Weinberger~\cite{BKSW}, Definition~3.1, Proposition~3.5 and equations
(3.2)--(3.4).  Comass conventions and the calibration framework are Harvey--Lawson~\cite{HarveyLawson}
(the comass is defined in \S II.3, equation~(3.1); no other numbered result of it is relied on here).  Mu-Tao Wang~\cite{Wang2001}, Lemma~3.1, gives the comass of a
two-form on \(\R^4\) as \(\max\{|\lambda_1|,|\lambda_2|\}\); it is a comass formula, not a rigidity
theorem.

\emph{The maximizer.}  The regular cyclic point is Karp~\cite{Karp2018}: Theorem~1.1 (the unique totally
nonnegative fixed point of the cyclic shift), (1.4) (its Pl\"ucker coordinates,
\(\prod_{r<s}\sin((i_s-i_r)\pi/n)\), to which the chord products of (P6) are proportional --- Karp's
formula carries no factor \(2\), and the two differ by the projectively irrelevant constant
\(2^{\binom k2}\)), Proposition~2.5 (equally spaced points on his curve \(f_k\), which is the
trigonometric moment curve for odd \(k\) and the symmetric moment curve for even \(k\)).  Karp proves no
extremal or stability property of it.  Ogranovich~\cite{Ogranovich} (an unpublished preprint) proves the
same point extremal for the \emph{ratio} functional \(\max\Delta/\min\Delta\) at \(k=2\) (his
Theorem~2.13) and conjectures the general case (his Conjecture~1.2); he proves no quantitative statement.
His Proposition~3.6 exhibits, for his functional at \(n\equiv2\pmod4\), a continuous family of extremal
points --- a reminder that uniqueness at the regular point is a property of the functional, not of the
point.

\emph{The two standard facts.}  Compound matrices and the eigenvalues of \(\wedge^kT\) (fact (S1)) are in
Bhatia~\cite{Bhatia}, \S I.5, and in Horn--Johnson~\cite{HJMA}, \S0.8; in the form used here see also
Bar-Shalom, Dalin and Margaliot~\cite{BDM}, Proposition~1.  For principal angles (fact (S2)), the
singular-value characterization is Bj\"orck--Golub~\cite{BG}, and the identity
\(\norm{\Pi_C-\Pi_E}=\sin\theta_{\max}\) for equidimensional subspaces is Stewart--Sun~\cite{StewartSun},
Theorem~I.5.5.  The Rayleigh decomposition of Lemma~\ref{lem:rayleigh} is folklore; it appears verbatim
as Lemma~1 of Garber et al.~\cite{Garber}, and is claimed here only as a step, not as a result.  It is
not the Davis--Kahan \(\sin\Theta\) theorem, which bounds subspace rotation under a matrix perturbation
rather than under a Rayleigh-quotient deficit.

\emph{What remains.}  The search was over arXiv, publisher pages and Crossref, and the two primary
sources \cite{HarveyLawson} and \cite{Federer} were read only at the places cited above.  A MathSciNet
pass and a citation sweep of \cite{Karp2018} would be the natural next step before any stronger word
than ``we have not found it'' is used.

\begin{remark}[a second route to the flagship's uniqueness clause]\label{rem:pp3}
Setting \(\varepsilon=0\) in Theorem~\ref{thm:main} recovers the uniqueness corollary
\cite[Corollary~12]{PPCP}:
for even \(k\), \(\Partpm(C)=\langle\widehat\xi_C,C_{2m}(A)\widehat\xi_C\rangle\le\lambda_1\) with
equality iff \(\widehat\xi_C=\pm\widehat\xi_E\), because \(\lambda_1\) is a \emph{simple} eigenvalue
(Lemma~\ref{lem:gap}(iv)); for odd \(k\),
\(\Partpm(C)=n\,a\,\langle\widehat\xi_{Q'},C_{2m}(A')\widehat\xi_{Q'}\rangle\le n\lambda'_1\) with
equality iff \(a=1\) and \(\widehat\xi_{Q'}=\pm\widehat\xi_{E'}\), i.e.\ \(C=\R\eta\oplus E'=E\).  The
inputs for the spectral argument are (P1)--(P5) and (S1), with (P6) placing the maximizing plane in the positive cell: in particular only the Pfaffian evaluation in the proof of
\cite[Lemma~6]{PPCP} and, for (P5), the \emph{inequality argument} in the proof of \cite[Lemma~8]{PPCP}.  The rigidity clause of
\cite[Lemma~6]{PPCP}, proved there by an interlacing-equality induction, and the equality
classification of \cite[Lemma~8]{PPCP} are \emph{not} used; the boundary companion \cite{RCPB} also
relies on those two equality cases in its uniqueness theorems.  Two structurally different routes
therefore reach the same conclusion.  Nothing in \cite{PPCP} or \cite{RCPB} depends on this
observation.
\end{remark}

\section{Limits of this note}\label{sec:open}

Nothing here has been read by an external mathematician.  The prior-art search reported in
\S\ref{sec:priorart} covered arXiv, publisher pages and Crossref only; MathSciNet, zbMATH and the
papers citing \cite{Karp2018} were not searched.

The equality case of Theorem~\ref{thm:main} is characterized for every \(1\le k\le n-1\) by
Lemma~\ref{lem:equality} and Corollary~\ref{cor:equality}: it is \(C=E\) alone for \(2\le k\le n-2\),
and every plane at the endpoints, where the relation is an identity.  The corresponding equality
analysis for the other deficits (\(\norm{\Pi_C-\Pi_E}^2\), \(1-|\langle\xi_C,\xi_E\rangle|\)) is not
attempted, and neither the optimality of the coefficient in Corollary~\ref{cor:projector} nor a sharp
constant for those deficits is established.

The exact checks cover \(3\le n\le10\), and the positivity threshold \(t_0(k,n)\) of the sharpness
curve has been located only at a grid of angles.  Lower positroid cells and collision cells, where the
relevant maximizer is the one of \cite{RCPB}, are not addressed.

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text,
software and other artifacts of this program were primarily generated by AI coding harnesses
(OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model
audits, each system checking work produced by the other. The author designed and directed the research
program. The computer checks reported in Appendix~\ref{sec:evidence} are evidence only and enter no
proof. \par
The decision to circulate this note, and the judgment that the process behind it makes the results
worth a referee's time, are the author's; the mathematics itself awaits external verification. The
results are offered as proof candidates pending external review, and no claim in this note should
be treated as established until that review has occurred.

\clearpage
\appendix
\section{Computational checks}\label{sec:evidence}

The statements of this note were fixed before any check was run.  The checks are evidence only: no
proof in this note depends on them.  Every decision in them is exact: each irrational quantity lives in
the real cyclotomic field \(\Q(2\cos(\pi/2n))\), equality is the zero polynomial, and a sign is decided
by interval Horner evaluation on a Sturm-isolated rational interval for the largest root of
\(\Psi_{4n}\).  Floating point appears only in constructing planes, in sanity assertions, and in
diagnostics that are reported but decide nothing.  The checks cover all \(44\) pairs with
\(3\le n\le10\), \(1\le k\le n-1\); \(28\) of them have \(K_{k,n}>1\).  Their output was reproduced
identically on three machines.  The scripts are not part of this deposit and are available from the
author on request.

\paragraph{Identities and spectrum.}  The three identities
\[
  \Partpm(C)=\bigl\langle\widehat\xi_C,C_{2m}(A)\widehat\xi_C\bigr\rangle
  =\frac{\det(M^{\mathsf T}AM)}{\det(M^{\mathsf T}M)},
  \qquad
  \Partpm(C)=n\,a\,\Part'(Q'),
  \qquad
  \ov(C,E)=a\,\ov'
\]
of \eqref{eq:evenform} and Lemma~\ref{lem:contract} hold exactly on every tested plane (\(14{,}000\)
even; \(16{,}482\) odd, plus \(318\) planes with \(C\subset\eta^\perp\), where \(\Partpm=0\) is
verified; these are the only tests of the boundary case \(a=0\)).  The following were verified
symbolically: the Fourier eigen-relations of (P4), the strict ordering of both cotangent families, the
simplicity of \(\lambda_1\), the identity \(\lambda_2=\rho\lambda_1\) with multiplicity \(2\) at the
\(28\) pairs with \(2\le k\le n-2\), the eigenvector equations \(C_{2m}(A)\xi_E=\lambda_1\xi_E\) and
\(C_{2m}(A)w_\pm=\pm\rho\lambda_1w_\pm\), and the identity \(K(1-\rho)=1\).  At the \(28\) pairs with
\(m\ge1\) and compound dimension \(\binom{n}{2m}\le70\) (a different set of \(28\)), an independent exact
integer characteristic polynomial matches the product formula.  At the \(8\) pairs with \(k=n-1\)
(\(\rho=0\)) the second-largest eigenvalue is \(0\) with multiplicity \(\binom{n}{2m}-1\) (the values
\(2,5,4,14,6,27,8,44\)), as Lemma~\ref{lem:gap}(iv) predicts.

\paragraph{The bound, and what the plane tests weigh.}  The inequality was tested on \(500\) random
integer planes and \(200\) near-maximizers per pair: \(30{,}800\) planes, with no violation.  That
count overstates the evidential weight, in three ways, each measured exactly on the tested planes:
\begin{itemize}
\item \emph{Identity pairs.}  \(11{,}200\) of the \(30{,}800\) sit at the \(16\) pairs with
  \(k\in\{1,n-1\}\), where \(K=1\) and the relation is the identity of
  Proposition~\ref{prop:identity}: a real check, but not a check of the constant.
\item \emph{Vacuity.}  Since \(1-\ov\le1\) always, the inequality holds trivially whenever
  \(\Partpm(C)/\Part(E)\le1-1/K=\rho\).  Of the \(14{,}000\) random planes at the \(28\) pairs with
  \(K>1\), only \(455\) (\(3.25\%\)) clear that threshold, and \(14\) of those pairs contribute none.
  Every one of the \(5{,}600\) near-maximizers at those pairs is non-vacuous.  So the tests that bear on
  the constant number \(6{,}055\) of \(30{,}800\) (\(19.7\%\)).
\item \emph{Duplication.}  The near-maximizer family repeats: only \(137\) of the \(200\) planes per
  pair are distinct as planes at \(27\) of the \(28\) pairs, and \(135\) at the remaining one,
  \((k,n)=(3,6)\), so \(27\cdot137+135=3{,}834\) of \(5{,}600\) at the \(K>1\) pairs are distinct; and at
  \((k,n)=(3,6)\), \(54\) of the \(200\) near-maximizers \emph{are} \(E\) itself, which accounts for that
  pair's \(54\) recorded equality cases.
\end{itemize}
The near-maximizer family is built from the direction the theory predicts is extremal, so these tests
alone cannot separate ``\(K\) is the supremum along this curve'' from ``\(K\) is the supremum over all
approach directions''.  A separate floating-point direction sweep addresses this: \(900\) random
tangent directions \(\times\) \(10\) geodesic radii per pair, Powell optimization of the defect over
the tangent space, and free optimization over \(n\times k\) matrices, for \(3\le n\le12\).  It found no
counterexample, and the optimizer walked back onto the predicted curve.

\paragraph{How close the bound is approached.}  Ranked by \(R/K\), the tightest approach among the
tested planes is at \((k,n)=(2,4)\): \(R/K=1.206846/1.207107=0.9997839\), a floating-point diagnostic,
not an exactly decided quantity.  (In absolute terms the largest ratio is at \((5,10)\), \(2.116558\)
against \(K=2.118034\), but that pair is the \emph{loosest} relative to its own constant,
\(R/K=0.9993033\).)  Off the test grid, a computation at \(80\) decimal digits along the
correct-phase curve of Proposition~\ref{prop:curve} gives
\[
  K-R=6.830127\times10^{-13}\quad\text{at }(k,n)=(7,12),\ t=10^{-6},
\]
with \(K=(3+\sqrt3)/2\) and \(\rho=1/\sqrt3\).  The ratio approaches \(K\) from below and never
exceeds it, and the figure matches the closed form \(K-R_+(t)=\tfrac12K\rho\sin^2t+O(t^4)\) of
Proposition~\ref{prop:curve} to eight digits.  The same behaviour was confirmed at
\((2,5),(3,6),(4,8),(5,10),(2,9),(6,9),(3,11)\).  Extended precision is needed here: the denominator
\(1-\Partpm/\Part(E)\) vanishes like \(t^2\), and at \(t=10^{-6}\) a double-precision evaluation of
the ratio has a noise floor of order \(10^{-4}\).  (For the same reason a floating-point search near
\(E\) can report a ratio exceeding \(K\) by \(\sim10^{-8}\) purely from conditioning, which is one
reason every decision in these checks is made in exact arithmetic.)  One pair, \((3,6)\), was rechecked in exact
rational arithmetic with no floating point anywhere: \(4{,}216\) planes, minimum slack
\(3/720002400008>0\).

\paragraph{Where the extremal curve leaves the positive cell.}  Proposition~\ref{prop:openness} is not
vacuous bookkeeping: the curve does leave \(\Gr_{>0}(k,n)\) at coarse angles.  The angle grid of the
exact checks, in the half-tangent parameter \(t\) (rotation angle \(\theta=2\arctan t\)), is the
\(13\) rational values
\[
  t\in\{1,\ \tfrac12,\ \tfrac13,\ \tfrac14,\ \tfrac15,\ \tfrac18,\ \tfrac1{10},\ \tfrac1{16},
  \ \tfrac1{32},\ \tfrac1{64},\ \tfrac1{100},\ \tfrac1{1000},\ \tfrac1{10000}\},
\]
and an exact computation in \(\Q(2\cos(\pi/2n))\) at those angles, over all \(28\) pairs with
\(2\le k\le n-2\), \(3\le n\le10\), gives the number of pairs whose curve point has all \(\binom nk\)
Pl\"ucker coordinates of one sign:
\begin{center}
\begin{tabular}{l|ccccccc}
 \(t\) & \(1\) & \(1/2\) & \(1/3\) & \(1/4\) & \(1/5\) & \(1/8\) & \(1/10\) and finer\\
\hline
 pairs with \(C(t)\in\Gr_{>0}\) & \(0\) & \(0\) & \(1\) & \(2\) & \(2\) & \(26\) & \(\mathbf{28}\)
\end{tabular}
\end{center}
So at each of the seven finest angles, \(t\le1/10\), including all the angles that carry the
\(R_+\uparrow K\) evidence, the curve point lies in the positive cell at every pair.  At \(t=1/8\) two
pairs, \((4,10)\) and \((6,10)\), are already outside; at \(t\in\{1/4,1/5\}\) only \((2,4)\) and
\((3,6)\) are inside; and at the quarter-turn \(t=1\) none is (\(14\) pairs have mixed signs, \(14\)
have a vanishing coordinate).  This is a statement about those grid points, not about the interval:
each Pl\"ucker coordinate is a polynomial in \(t\), and nothing computed here rules out a sign change
between grid points.  The threshold \(t_0(k,n)\) of Proposition~\ref{prop:openness} exists by that
proposition; it has not been isolated exactly.

\paragraph{Negative controls.}  Three negative controls fail as they should, which shows that the
checks can detect a wrong statement.
(g1) For the equal-singular-value kernel \(J\oplus J\) (\(n=4\)) and \(J\oplus J\oplus J\) (\(n=6\)) at
\(k=2\), the top eigenvalue of \(\wedge^2\) has multiplicity \(4\) resp.\ \(9\), two orthogonal planes
both attain the maximum, and a whole Wirtinger family has zero deficit at every rational angle: the
bound fails for \emph{every} finite constant.  This isolates simplicity of the top eigenvalue, that is,
the strict ordering of the cotangent spectrum, as the hypothesis the bound rests on.
(g2) The wrong constants \(K-1/100\), \((K+1)/2\) and \(1/(1-\rho^2)\) are each violated at a recorded
angle on the correct-phase curve at all \(28\) pairs with \(2\le k\le n-2\), and \(1/(1-\rho^2)\) is
violated on \(1{,}822\) of the tested planes.
(g3) The wrong phase never exceeds \(1/(1-\rho^2)<K\).

\end{document}